\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1in,top=.95in,bottom=.81in,headheight=16pt,headsep=17pt,footskip=29pt]{geometry}
\makeatletter
\def\ps@lemma{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\normalfont\small
    \textit{Project Lemma}\enspace\PLnumber\hfil
    \@date\enspace$\cdot$\enspace Version~\PLversion}%
    \vskip4pt\hrule height .35pt}}%
  \def\@oddfoot{\normalfont\small\hfil\thepage\hfil}%
  \let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\renewcommand{\maketitle}{%
  \par\begingroup\centering
  {\LARGE\bfseries\@title\par}\vskip10pt
  {\large\@author\par}\endgroup\vskip5pt}
\makeatother
\newcommand{\PLsubjects}[2]{\par\begingroup\small
  \noindent\textbf{Keywords}\quad #1\par
  \noindent\textbf{Mathematics Subject Classification (2020)}\quad #2\par\endgroup}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{plain}
\newcommand{\PLreferences}{%
  \small\let\PLorigbib\thebibliography
  \renewcommand{\thebibliography}[1]{\PLorigbib{##1}%
    \setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}}}
\newcommand{\PLnumber}{009}
\newcommand{\PLversion}{1.0.5}
\DeclareMathSizes{10}{10}{8}{7}
\DeclareMathSizes{10.95}{10.95}{8}{7}
\ifdefined\XeTeXversion\else
  \IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{}
\fi
\ifdefined\XeTeXversion
\newcommand{\PLpaint}[2]{#2}
\newcommand{\PLbox}[2]{\begingroup\setbox0=\hbox{\kern\fboxsep #2\kern\fboxsep}%
\rlap{\PLpaint{#1}{\vrule width\wd0 height\ht0 depth\dp0}}\box0\endgroup}

\else
\usepackage{xcolor}
\let\PLbox\colorbox
\let\PLpaint\textcolor
\definecolor{sea}{HTML}{185B61}
\definecolor{hot}{HTML}{AA3926}
\definecolor{ice}{HTML}{F1F4F5}
\fi
\hypersetup{pdftitle={Longest Zebra Paths on Four Exceptional Rectangular Boards},pdfauthor={Troy Valiyaparampil},
  pdfsubject={Exact maximum zebra paths on four boards, with integer vertex and cut weights for the matching upper bounds.},
  pdfkeywords={zebra leaper, longest path, Hamilton path, rectangular chessboard, cut certificate, MSC 05C45, 00A08}}
\title{Longest Zebra Paths on Four\\Exceptional Rectangular Boards}
\author{Troy Valiyaparampil\\{\small Independent researcher}}
\date{19 December 2026}
\newcommand{\datatitle}[2]{\par\smallskip\refstepcounter{table}\label{#1}%
  \noindent{\normalfont\small\textbf{Table~\thetable.} #2\par}\smallskip}
\newcommand{\PLat}[3]{\put(#1,#2){\makebox(0,0){#3}}}
\newcommand{\PLdot}[4]{\put(#1,#2){\PLpaint{#3}{\circle*{#4}}}}
\newcommand{\PLbar}[5]{\put(#1,#2){\PLpaint{#5}{\rule{#3pt}{#4pt}}}}
\newcommand{\figtitle}[2]{\par\smallskip\refstepcounter{figure}\label{#1}%
  \noindent{\normalfont\small\textbf{Figure~\thefigure.} #2\par}\medskip}
\begin{document}
\maketitle
\begin{abstract}
The maximum numbers of squares visited by a simple \((2,3)\)-leaper
path on the boards \(5\times11\), \(5\times12\), \(5\times13\), and
\(15\times9\) are \(54\), \(59\), \(63\), and \(133\), respectively.
These are the four boards excluded from the open-tour classification
of Mohd Yusof, Ong and Wong. Explicit paths give the lower bounds.
For the upper bounds, adding a universal vertex closes each candidate
path into a cycle, and integer weights on vertices and cuts rule out
such cycles. The verification uses the paths and integer certificates
directly in Lean.
\end{abstract}
\PLsubjects{zebra leaper, longest path, Hamilton path, rectangular chessboard, cut certificate}{05C45, 00A08}

\section{Related work and the four boards}

A zebra move changes the two coordinates by absolute differences
\(2\) and \(3\) in either order. The zebra graph of an \(h\times w\)
board has the squares as vertices and these moves as edges.
A path visits distinct squares, and here its size is the number of
squares visited. A spanning path is an open zebra tour.

Mohd Yusof, Ong and Wong exclude the four boards below in Theorem~8
of their open-tour classification for \(5p\times n\) boards \cite{yow}.
Jelliss had already given forced-cycle arguments ruling out open
tours on \(5\times11\) and \(5\times13\). His argument for
\(5\times12\) rules out a closed tour \cite[p.~31]{jellissnotes}.
Jelliss reports that Awani Kumar studied longest paths on the boards
\(5\times6\) through \(5\times15\) \cite{jellissweb,kumar153}.
Kumar also published further work on five-rank boards and a study of
nine-rank boards \cite{kumar156,kumar159}. These records leave priority for the exact values in Table~\ref{tab:max} undetermined.

\begin{theorem}\label{thm:main}
The maximum path sizes in the four zebra graphs are as follows.
\[
\begin{array}{c|rrrr}
\text{Board} & 5\times11 & 5\times12 & 5\times13 & 15\times9\\ \hline
\text{Squares visited} & 54 & 59 & 63 & 133
\end{array}
\]
\end{theorem}
\datatitle{tab:max}{Maximum numbers of distinct squares, with both endpoints free.}

Figure~\ref{fig:witness} realizes the first entry of Table~\ref{tab:max}.
Read the visit numbers in order. The first two jumps go two rows down
and three columns alternately right and left. To rule out a 55th square,
close a hypothetical full path into a cycle and bound its weight.

\begin{figure}[!htb]
\centering\small
\begin{minipage}{.24\linewidth}\centering
\setlength{\unitlength}{1pt}
\begin{picture}(104,91)
\multiput(12,5)(18,0){6}{\PLbar{0}{0}{.45}{80}{sea}}
\multiput(12,5)(0,16){6}{\PLbar{0}{0}{90}{.45}{sea}}
\put(0,0){\PLpaint{hot}{\linethickness{1.5pt}\qbezier(39,77)(66,61)(93,45)}}\put(0,0){\PLpaint{hot}{\linethickness{1.5pt}\qbezier(93,45)(66,29)(39,13)}}
\PLdot{39}{77}{hot}{13}\PLdot{93}{45}{hot}{13}\PLdot{39}{13}{hot}{13}
\PLat{39}{77}{\PLpaint{white}{1}}\PLat{93}{45}{\PLpaint{white}{2}}\PLat{39}{13}{\PLpaint{white}{3}}
\PLat{21}{77}{--}
\end{picture}
\end{minipage}\hfill\begin{minipage}{.74\linewidth}\centering
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{|*{11}{c|}}\hline
-- & \PLpaint{hot}{\textbf{1}} & 6 & 11 & 28 & 51 & 16 & 33 & 38 & 43 & 24 \\ \hline
49 & 8 & 19 & 4 & 13 & 26 & 31 & 40 & 21 & 36 & 45 \\ \hline
10 & 29 & 54 & 17 & \PLpaint{hot}{\textbf{2}} & 47 & 42 & 23 & 52 & 15 & 34 \\ \hline
5 & 12 & 27 & 50 & 7 & 20 & 37 & 44 & 25 & 32 & 39 \\ \hline
18 & \PLpaint{hot}{\textbf{3}} & 48 & 9 & 30 & 53 & 14 & 35 & 46 & 41 & 22 \\ \hline
\end{tabular}
\end{minipage}
\figtitle{fig:witness}{The first two jumps in columns \(0\) to \(4\) and the full \(54\)-square path.
Count rows down and columns right from the unvisited corner \((0,0)\).}
\end{figure}

\section{A weighted bound for cycles}

Let \(G=(V,E)\) be a finite simple graph, and suppose that a cycle
has vertex set \(U\subseteq V\) and edge set \(F\subseteq E\).
Give every vertex \(v\) an integer weight \(y_v\). Choose a list of
cuts \(S_1,\ldots,S_c\subseteq V\) with positive integer weights
\(z_1,\ldots,z_c\). Each cut must meet \(U\) on both sides.
Write \(\delta(S_j)\) for the edges with exactly one endpoint in \(S_j\).
For each edge \(ab\), let \(J(ab)=\{j: ab\in\delta(S_j)\}\).
For an edge \(ab\), define its score and its nonnegative part by
\[
 s(ab)=y_a+y_b+\sum_{j\in J(ab)}z_j,
 \qquad q(ab)=\max\{0,s(ab)\}.
\]
The degree equations contribute \(2\sum_{v\in U}y_v\) to the total
score on the cycle. Each cut contributes at least \(2z_j\), since
the cycle must cross to the other side and back. These are the
degree and cut conditions underlying the standard subtour relaxation
for the traveling-salesman problem \cite{dfj}. Since the cycle uses
each of its edges once, we have
\begin{equation}\label{eq:capacity}
 2\sum_{v\in U}y_v+2\sum_{j=1}^c z_j
 \ \le\ \sum_{e\in F}s(e)
 \ \le\ \sum_{e\in E(G[U])}q(e).
\end{equation}
If the left side exceeds the right, \(G[U]\) has no spanning cycle.
The formal proof counts ordered pairs, doubling both bounds by symmetry.

\section{Certificates and paths}

Join a dummy vertex \(\ast\) to every square. Closing a path of at least two
squares through \(\ast\) gives a cycle. Each cut below omits \(\ast\)
and contains at least two squares, so it meets this cycle on both sides
even when the path misses one square.

For the board in Figure~\ref{fig:witness}, a full path would give a cycle
through all 55 squares and \(\ast\). Number squares by \(11r+c\)
starting at zero. Assign \(\ast\) weight \(-1\). In rows 0, 1 and 2
use Table~\ref{tab:weights}.
\[
\begin{array}{c|rrrrrrrrrrr}
0&+&+&+&-&+&0&+&-&+&+&+\\
1&+&+&-&-&-&+&-&-&-&+&+\\
2&+&-&0&-&0&-&0&-&0&-&+
\end{array}
\]
\datatitle{tab:weights}{Weights for \(5\times11\), in column order. Signs denote unit weights.}
Reflect rows 1 and 0 into rows 3 and 4. Give the cut
\(\{5,24,30,49\}\) weight 1. Only four edges score two,
\((2,33),(8,43),(11,46),(21,52)\), and four score one,
\((1,26),(9,28),(26,45),(28,53)\). The first two jumps in Figure~\ref{fig:witness} use
\(1,26,45\) in this numbering. All other edges outside the two lists score at most zero.
The vertex weights sum to 6, so \eqref{eq:capacity} would require
\(2\cdot6+2=14\le 4\cdot2+4=12\). This rules out 55 and completes
the first column of Theorem~\ref{thm:main}.

For \(5\times11\) and \(5\times12\) we exclude a full path.
For \(5\times13\) and \(15\times9\) we must exclude paths missing
one square. Write \(H\) for the full augmented graph. Omitting \(a\)
subtracts \(y_a\) from the vertex sum and \(R_a=\sum_{b:\,ab\in E(H)}q(ab)\)
from \(Q=\sum_{e\in E(H)}q(e)\). Table~\ref{tab:bounds} gives the
left side of \eqref{eq:capacity} minus the right, minimized over omissions
and counting unordered edges.
\datatitle{tab:bounds}{Excluded path sizes and the smallest surplus over capacity.}
\begin{center}\small
\begin{tabular}{c|r|r|r|r}
Board & Excluded size & Omission cases & Certificates & Min. margin\\ \hline
\(5\times11\) & 55 & 1 & 1 & 2\\
\(5\times12\) & 60 & 1 & 1 & 2\\
\(5\times13\) & 64 & 65 & 10 & 1\\
\(15\times9\) & 134 & 135 & 1 & 2
\end{tabular}
\end{center}
For instance, on \(15\times9\) the one weight list has \(Q=56\),
\(\sum_{v\in V(H)} y_v=28\), and two cuts of weight one.
For every omitted square \(a\), the checked inequality is
\[
56-R_a < 2(28-y_a)+4.
\]
On \(5\times13\), a finite table assigns one of the ten weight
lists to each of the 65 possible omitted squares. Taking an initial
segment of any longer path would give a path of the excluded size,
so these exclusions give the desired upper bounds.

The lower bounds use one explicit ordered list of distinct squares
per board. Coordinates in the source start at zero. The paths omit
\((0,0)\) on \(5\times11\), \((2,0)\) on \(5\times12\),
\((0,0),(2,0)\) on \(5\times13\), and \((0,0),(0,2)\) on
\(15\times9\). Verification checks the range, distinctness, and both
coordinate differences of every consecutive pair. Their sizes are
one less than the excluded sizes in Table~\ref{tab:bounds}, proving
Theorem~\ref{thm:main}.

\section*{Concluding remarks}
The row correction \(R_a\) separates the choice of missing square from
the edge scores. One list handles all \(135\) omissions on \(15\times9\),
whereas the \(5\times13\) certificate uses ten.

\section*{Verification}

A SAT search found the paths and candidate cuts. Rational linear
feasibility supplied vertex and cut weights, which were scaled to
integers. The proof uses the resulting lists and integer comparisons.
Lean~4.36.0 checks the path witnesses, the capacity inequality, and
its application to each full board or possible omission. No SAT or
linear solver runs in the proof replay.
The \href{https://github.com/troytsv/project-lemma/tree/zebra-paths-v1.0.5/problems/009-zebra-paths}{tagged source} includes \texttt{check\_examples.py}
and the four paths and weights in \texttt{solution/certificates.json}.
\par\smallskip\noindent{\ttfamily\footnotesize
\def\tagaddress{https://github.com/troytsv/project-lemma/releases/tag/zebra-paths-v1.0.5}%
\href{\tagaddress}{\tagaddress}\par}

\paragraph{Contributions.} Troy Valiyaparampil directed the investigation. AI systems in OpenAI Codex helped select the problem, searched for paths, developed the proofs, wrote the Lean formalization and drafted the paper.

\raggedright
\PLreferences
\bibliographystyle{plain}
\bibliography{references}

@article{yow,
  author = {Yusof, Nur Narimah Mohd and Ong, Siew Hui and Wong, Kok Bin},
  title = {On {$(2,3)$}-Knight's Tours on Rectangular Chessboards},
  journal = {Mathematics},
  volume = {14},
  number = {14},
  pages = {2601},
  year = {2026},
  doi = {10.3390/math14142601},
  note = {\href{https://doi.org/10.3390/math14142601}{doi:10.3390/math14142601}}
}

@misc{jellissnotes,
  author = {Jelliss, George Peter},
  title = {{Knight's Tour Notes}, Vol.~10, {Augmented Knight \& Leaper Tours}},
  year = {2019},
  note = {\href{https://www.mayhematics.com/ktn/KTN10_Leapers.pdf#page=31}{Zebra section, p.~31}}
}

@misc{jellissweb,
  author = {Jelliss, George},
  title = {Leapers at Large},
  year = {2001},
  note = {Revised 2022. \href{https://www.mayhematics.com/t/pl.htm}{Online notes}}
}

@article{kumar153,
  author = {Kumar, Awani},
  title = {Studies in Tour of {Zebra} {$\{2,3\}$} on {$5\times n$} Board},
  journal = {idee \& form},
  note = {No.~153},
  pages = {5187--5189},
  month = jan,
  year = {2022}
}

@article{kumar156,
  author = {Kumar, Awani},
  title = {Further Studies in Tour of {Zebra} {$\{2,3\}$} on {$5\times n$} Board},
  journal = {idee \& form},
  note = {No.~156},
  pages = {5286--5290},
  month = oct,
  year = {2022}
}

@article{kumar159,
  author = {Kumar, Awani},
  title = {Studies in Tour of {Zebra} {$\{2,3\}$} on {$9\times n$} Board},
  journal = {idee \& form},
  note = {No.~159},
  pages = {5405--5408},
  month = jul,
  year = {2023}
}

@article{dfj,
  author = {Dantzig, George and Fulkerson, Ray and Johnson, Selmer},
  title = {Solution of a Large-Scale Traveling-Salesman Problem},
  journal = {Journal of the Operations Research Society of America},
  volume = {2},
  number = {4},
  pages = {393--410},
  year = {1954},
  doi = {10.1287/opre.2.4.393},
  note = {\href{https://doi.org/10.1287/opre.2.4.393}{doi:10.1287/opre.2.4.393}}
}
\end{document}